\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite-fold representations with one square root},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Finite-fold representations with one square root}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft 120A, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real multiquadratic
field over which a plane cubic with one ordinary integer
coordinate and one algebraic integer represents every
computably enumerable set with finite fibres.
The algebraic coordinate has degree two, and a degree-seven curve
suffices when both coordinates range over the ring of integers.
A weighted sieve limits the new prime divisors at each
step, leaving two quadratic factors whose product gives
an effective finite list of possible inputs.
Prescribed ramification excludes the unwanted inputs,
and finiteness for conjugate pairs protects the old
solutions.
Over the ordinary integers we prove a sharp bound on
the number of positive square classes that a nonnegative
projection with one auxiliary integer can contain.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Can one ordinary integer and one square root represent
an arbitrary computably enumerable set by a single
equation? If the square root belongs to a fixed number
field, the family below has an effective decision
procedure. We obtain a different answer in a fixed
infinite extension with a decidable membership test.

Sun and Xie~\cite[Theorem~1.1]{SX} give representations
with five ordinary integers, or three integers and one
nonnegative integer. Shlapentokh~\cite{Sh103} studied
Diophantine definitions and undecidability in extensions
of totally real fields. Ganz~\cite[Theorem~5.2(3)]{Ganz103}
constructs a computable algebraic field with a decidable
root problem and a complete problem for systems of
quadratics in three variables. Here the domain of the
first coordinate matters even on a plane curve. Our
equation has no solution with both coordinates in
\(\Z\). The ordinary three- and four-integer problems
are left open.

\begin{definition}\label{def:tag120}
Fix a computable enumeration of programs. Let \(W_j(e)\)
denote the set of distinct nonnegative integers printed
by program \(j\) on input \(e\), with \(0\in\mathbb N\).
Work in a computable algebraic closure of \(\Q\).
For a number field \(E\), a finite set \(S\) of its
finite places and an algebraic extension \(K/E\), write
\(\mathcal O_{K,S}\) for the union of the rings of integers
of finite layers, with denominators allowed above \(S\).
Effective Northcott means that one can list all elements
up to any rational bound on absolute multiplicative height.
\end{definition}

For \(m\ge3000\) put
\begin{equation}\label{eq:tag120}
\begin{aligned}
 B_i(m)&=m^2+i^2\quad(1\le i\le39),&
 B(m)&=3\prod_{i=1}^{39} B_i(m),\\
 f_m(X)&=X^3-mX^2-(m+3)X-1,&
 H_m(U)&=B(m) f_m(B(m)U).
\end{aligned}
\end{equation}
At the first entry use the fixed input
\begin{equation}\label{eq:first120}
           m=3001+147\big((j+e)^2+j\big)^2 .
\end{equation}
A partition by outputs means one nonempty finite set
of points for each distinct output, with no other
points. The sets are computable given the output for
the upper ring and for any indicated domain with
decidable membership.

\subsection{Main result}
For the general case below \(V_k\) is a fixed polynomial
obtained by a tree of quartic forms as specified in
Section~2. We give the statement in full because the
mixed domain and the common ring lead to different degrees.

\begin{restated}{th:tag120}

There is a computable totally real Galois extension
\(L/\Q\) with group \(\prod_{\mathbb N} C_2\).
Every \(EL\), with \(E\) a number field, has effective
Northcott and decidable membership, also for
\(\mathcal O_{EL,S}\). With \eqref{eq:first120}, each
row below gives a partition by the outputs of \(W_j(e)\).
Here \(k\ge1\) is arbitrary and \(Q_k=\sum_{a=1}^k x_a^2\).
\[
\begin{array}{c|c|c}
  \text{equation*}&\text{domain in coordinate order}&\text{degree}\\ \hline
  z^2=H_m(U)&\Z\times\mathcal O_L&3\\
  z^2=H_m(Q_k)&\Z^k\times\mathcal O_L&6\\
  z^2=H_m(T^3)&\mathcal O_L^2&9\\
  z^2=H_m(Q_k^3)&\mathcal O_L^{k+1}&18
\end{array}
\]
Every last coordinate in the first two rows has absolute
degree exactly two. Both signs occur. In each of the last
two rows every output supplies a point whose preceding
coordinates are ordinary integers and whose last coordinate
has degree two. The partitions in the first two rows also
hold on restricting the last coordinate to positive square
roots in \(L\) of positive nonsquare integers.

For each \(E,S\) and \(k\ge1\) one can compute another
input polynomial \(m=m(j,e)\) giving the same partitions
for the first two rows with the last coordinate in any ring
\[
              \mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}.
\]
The first row even allows \(U\in\mathcal O_{E,S}\), with
\([E(z):E]=2\) at every point. The third row works over
\(R^2\). The fourth works over \(R^{k+1}\) for totally
real \(E\) and empty \(S\). For arbitrary \(E,S\) we
can replace \(Q_k\) there by the polynomial \(V_k\)
defined below. Each output still supplies a point with
ordinary first coordinates and \(z\in\mathcal O_L\).
\end{restated}

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=large,row sep=large]
  t\arrow[r,mapsto]\arrow[dr,mapsto]&
  T=t^4\arrow[d,mapsto,"T\mapsto T^3"]\\
  z=\sqrt{H_m(t^{12})}\arrow[r,phantom,"\longleftrightarrow"]&
  U=t^{12}
\end{tikzcd}\)
\caption{One step supplies a point in both domains.
The bottom row gives the point on the cubic, and
\(T\) gives its lift to the curve of degree nine.}
\end{figure}

For example \(m(0,0)=3001\), \(m(0,1)=3148\).
Modulo 47 the coefficient \(B(3001)\) is 14, so
\(B(3001)5^{12}\equiv17\). This is a root of
\(f_{3001}\), while \(f_{3148}\) has no root there.
The example after the proof checks the next power
of 47. The diagram explains how the very same value
enters both equations.

The choice of 39 factors follows from Richert's
weighted sieve~\cite{Richert120}. At most 37 additional
prime factors can occur, and the remaining two factors
give a quartic equation to which the effective bounds
of B\'erczes, Evertse and Gy\H{o}ry~\cite{BEG} apply.
We use the distinct cubic fields of Shanks and the
classification proved by Hoshi~\cite{Shanks118,Hoshi118}
to separate the resulting list. The two-coordinate
problem is optimal in variable count for the common ring,
since one can test the roots of a univariate polynomial.
We make no optimality assertion about the degrees.
Theorem~\ref{th:seven120} uses the classical quartic
family discussed by Lazarus~\cite{Lazarus120} to lower
the common-ring degree. For this second construction
write \(n=42002\) and define \(A_m=3\prod_{i=1}^n(m^2+i^2)\),
\(a_m=25m+2\), \(g_m(X)=X^4-a_mX^3-6X^2+a_mX+1\),
\(P_m(U)=A_m f_m(A_mU)\) and \(R_m(T)=P_m(T)g_m(A_mT)\).
\begin{restated}{th:seven120}

There exists a computable totally real Galois extension
\(L_7/\Q\) with group \(\prod_{\mathbb N}C_2\).
Every \(EL_7\) for a number field \(E\) has effective
Northcott and decidable membership, also for its ring
of integers outside any given finite set of places of \(E\).
For \(m\) given by \eqref{eq:first120} and any \(k\ge1\),
each of the following solution sets partitions into
nonempty finite sets indexed by the distinct outputs
of \(W_j(e)\).
\[
\begin{array}{c|c|c}
 \text{equation*}&\text{domain}&\text{degree in the unknowns}\\ \hline
 z^2=P_m(U)&\Z\times\mathcal O_{L_7}&3\\
 z^2=P_m(Q_k)&\Z^k\times\mathcal O_{L_7}&6\\
 z^2=R_m(T)&\mathcal O_{L_7}^2&7\\
 z^2=R_m(Q_k)&\mathcal O_{L_7}^{k+1}&14
\end{array}
\]
Here \(Q_k=\sum_{i=1}^k x_i^2\). All further conclusions
of Theorem~\ref{th:tag120} hold with these equations and
\(L_7\) in place of \(L\), including those for general
\(E,S\) with a computable change of the input polynomial.
In particular the last row over an arbitrary intermediate
ring uses \(V_k\) in place of \(Q_k\) when required.
The first two rows have only quadratic last coordinates
over \(\Q\) for ordinary integer first coordinates.
\end{restated}

For the same two labels, reduction modulo \(84407\)
gives \(A_m\equiv15597\). Taking \(t=7828\) makes
\(A_mt^4\equiv78347\), a simple root of \(f_m\)
at which \(g_m\) is nonzero. The larger product in
\(A_m\) pays for a sieve estimate valid for a reducible
polynomial. We have no claim of optimality for the
input degree.

\subsection{A bound over the ordinary integers}
Write \(D_F=\{u\in\Z:\exists y\in\Z,\ F(u,y)=0\}\)
for \(0\ne F\in\Z[U,Y]\). Ganz's estimate
\cite[Theorem~11.6]{Ganz103} permits order of growth
\(\sqrt X\) for a nonnegative projection. We obtain
a separate bound on the number of full square classes
at this scale.
\begin{restated}{th:classes120a}

Suppose \(D_F\subseteq\Z_{\ge0}\) and \(r=\deg_Y F\).
There are at most \(\lfloor r/2\rfloor\) positive squarefree
integers \(d\) for which the estimate
\[
    \#\{1\le t\le T:d t^2\in D_F\}=O_{F,d}(\sqrt T)
\]
fails. In particular an equation with one auxiliary integer
representing precisely a union of \(s\ge1\) distinct positive
square classes together with zero has least possible
auxiliary degree \(2s\). An infinite union of such classes
has no representation with one auxiliary integer, whether
or not zero is included.
\end{restated}
For example, representing zero together with all squares
and twice all squares requires degree four in \(Y\).
The product \((U-Y^2)(U-2Y^2)\) attains it.
Corollary~\ref{cor:countclasses120a} shows that the
square-root predicate for \(L_7\) itself has order of
growth \(\sqrt X\), yet no such polynomial suffices.
Theorem~\ref{th:full120a} computes every fully covered
class even for projections containing negative integers.
In Corollary~\ref{cor:hierarchy120a} we also determine
the complexity of infinitude for the fixed family.

\section{Finiteness and the possible labels}

\subsection{Integral points in quadratic extensions}

We use Shanks' cyclic cubic fields \(K_m\), the splitting
fields of \(f_m\). The only possible rational roots
\(\pm1\) fail and
\(\operatorname{disc} f_m=D(m)^2\) with
\(D(m)=m^2+3m+9\). The three roots are real and
\(K_m\) has degree three. For \(m\ge3000\) the fields
are pairwise distinct by the classification of Okazaki
as proved by Hoshi~\cite{Shanks118,Hoshi118}.

For a fixed finite layer we need effective lists. To
choose a new layer it suffices to know that among
infinitely many distinct candidates only finitely many
fail a prescribed test.

On a smooth projective geometrically integral curve \(C\) of genus
at least three over a number field \(J\), fix affine coordinates on
an affine open and allow finitely many denominator places.
Only finitely many quadratic extensions of \(J\) give a new integral
point there, away from those places, whose conjugate pair
\(P+P'\) has \(h^0=1\) over the algebraic closure. Indeed work in the symmetric square. After translating the Abel image \(W_2\) into the Jacobian,
Faltings' theorem~\cite{Faltings101} gives a finite union of
abelian translates for the closure of the indicated images.
No abelian surface translate can occur, since it would be all
of \(W_2\), whose differences generate the Jacobian. Above a
general point of each elliptic translate the Abel map has a
rational inverse, since a divisor with \(h^0=1\) is the only
member of its linear system. Some coefficient of the product
of the two generic affine linear forms evaluated at \(P,P'\)
is nonconstant there, since those coefficients determine the
unordered pair. It takes integral values away from the fixed
places. Siegel's theorem~\cite[\S1]{ABP} gives finiteness, since a nonconstant function on an elliptic curve has a pole. One may enlarge the set of places once more to use affine coordinates integral over the ring generated by the function. The remaining images have only
one preimage of the indicated kind apiece.

For fixed \(m\) we apply the effective bounds of
B\'erczes, Evertse and Gy\H{o}ry~\cite[Theorem 2.2]{BEG}
to the two equations
\[
              z^2=H_m(U),\qquad z^2=H_m(T^3).
\]
The respective polynomials are separable of degrees
three and nine, since \(f_m(0)=-1\). In the second case
the smooth completion has genus four. If a point over a
quadratic extension has \(T\notin J\), the evaluations of
\(dT/z,T\,dT/z\) at the conjugate points are independent,
also at finite branch points by implicit differentiation.
Riemann--Roch gives \(h^0=1\). Hence only finitely many
quadratic extensions add such a \(T\). In the first case
we only allow \(U\) in the specified ground ring.

For general \(E,S\) take a rational prime \(b>2\)
unramified in \(E\). Form a binary tree with \(k\)
leaves, the first leaf directly below the root for \(k>1\),
and the remaining subtree balanced. Combine two child
values by \(u^4+bv^4\). The output is \(V_k\), with
\(V_1=x_1\). For \(k=2,3\) the degrees are four and
sixteen. A nonzero target \(a\) gives a smooth plane
quartic \(u^4+bv^4=a\) of genus three. Its canonical
linear system separates any two points, so the preceding
finiteness argument applies to every new quadratic
point. The effective list follows by solving
\(u^4=a-bv^4\) with the superelliptic bound
\cite[Theorem 2.1]{BEG}. At target zero the only
decomposition is trivial in every multiquadratic
extension of \(E\). Indeed \(X^4+b\) is Eisenstein at a
place above \(b\). Its root field is totally ramified
there and cannot contain \(i=\sqrt{-1}\) unless already
in \(E\). A subextension of a multiquadratic extension
would be Galois, hence contain \(i\). If \(i\in E\),
the quartic root field is cyclic of order four instead.
Both alternatives rule out such a subextension.

For totally real \(E\) and empty \(S\), \(Q_k(\mathbf x)=T\)
implies \(H(x_a)\le H(T)^{1/2}\) for the absolute
multiplicative height \(H\), by considering all real
embeddings and using integrality. This gives finite lists
in each layer and a height bound for protecting an old
decomposition. For ordinary integer tuples the corresponding
decompositions of \(U\) are finite by inspection.

\subsection{A finite list before the extension}

\begin{lemma}\label{lem:list120}
Let \(\Sigma\) be a finite set of rational primes containing
those dividing \(6\prod_{1\le i<j\le39}(j^2-i^2)\).
Consider number fields \(J\) in which every rational prime
ramifying in \(J\) outside \(\Sigma\) belongs to one of the
following sets.
\begin{enumerate}
\item An arbitrary set of primes \(q>39\) congruent to
\(-1\bmod4\).
\item An arbitrary set of at most 37 further primes.
\end{enumerate}
There is a computable finite list, depending only on
\(\Sigma\), containing every integer \(l\ge3000\) for
which \(z^2=H_l(U)\) has a point in any such \(J\)
integral outside \(\Sigma\).
\end{lemma}
\begin{proof}
No prime of the first set divides any \(B_i(l)\) since
\(-1\) is a nonsquare and \(q>i\). Each prime of the
second set outside \(\Sigma\) divides at most one
\(B_i(l)\). Thus two distinct indices \(i,j\) are
untouched. Outside \(\Sigma\) every prime dividing
either of their factors is unramified, divides no
other factor and sees
\(f_l(B(l)U)\equiv-1\) at every place above it.
The square equation forces its valuation in the factor
to be even. Consequently
\[
     (l^2+i^2)(l^2+j^2)=d w^2,\quad w\in\Z,\qquad
                  d\mid\prod_{p\in\Sigma}p,\quad d>0.
\]
Run the effective hyperelliptic bound for each pair
and each \(d\). The quartic has four distinct roots.
This constructs the list before any of the exceptional
primes outside \(\Sigma\) are known.
\end{proof}

\subsection{Prescribing the prime divisors}

An entry consists of \(E,S,k\). The first entry is
\(\Q,\varnothing,1\) and will also treat the sums of
squares of all lengths in the first assertion. We need
separate sets of labels even when a base field contains
cyclic cubic fields. Put \(F=\Q(\zeta_3)\).

Write
\(\lambda=3\zeta_3\), so \(D(m)=(m-\lambda)(m-\bar\lambda)\).
For the \(i\)-th entry let \(N_i^*\) be the normal closure of
\(E_i F\) over \(\Q\). We choose positive integers \(M_i,H_i\)
and a prime \(p_i^*>5\) such that the labels
\begin{equation}\label{eq:family120q}
                      m=M_i+H_i u^2,\qquad u\in\mathbb N,
\end{equation}
have the following properties.
\begin{enumerate}
\item \(p_i^*\) is unramified in \(N_i^*\),
ramified in every \(K_m\) of family \(i\) in the range
\(m\ge3000\), and unramified in all the other families.
\item For each cyclic cubic subfield of \(N_i^*\) over
\(\Q\) there is a prime inert in that subfield and
split completely in every \(K_m\) in family \(i\).
\end{enumerate}
These conditions separate different families at the primes used below.

For the inductive choice keep the square classes
\[
     \delta_i=(\lambda-M_i)/H_i,\qquad
     \bar\delta_i=(\bar\lambda-M_i)/H_i
\]
jointly independent in \(F^\times/F^{\times2}\).
Given the earlier families, take \(p_i^*\) split in \(F\)
such that all the previous classes reduce to nonsquares
at a place above it. Chebotarev gives such primes in the
multiquadratic extension by simultaneous sign change.
One can apply it over \(F\) and keep only degree-one
primes. Avoid the preceding constants, their prime supports,
all earlier auxiliary primes of this construction and the
primes ramified in \(N_i^*\). Thus \(D(m)\) is a unit at
\(p_i^*\) for every earlier family, since its vanishing
would make one of those nonsquares a square.

For each cyclic cubic subfield of \(N_i^*\) choose a
different fresh prime greater than three inert in it.
Require \(m\equiv-3/2\) at these primes. This is a split
specialisation since \(f_{-3/2}(1)=0\) and \(D(-3/2)=27/4\)
is a unit there. At \(p_i^*\) require \(p_i^*\Vert D(m)\)
by prescribing a lift of one simple root modulo \((p_i^*)^2\).
At each earlier \(p_j^*\) require \(m\equiv0\), giving
a unit discriminant. Add \(m\equiv1\bmod3\). Let \(H_i\) be a common multiple
of these moduli. At another fresh prime \(v_i>5\) split
in \(F\), avoiding \(H_i\) and every earlier square-class
support, impose \(v_i\Vert D(M_i)\). Take \(M_i\ge3000\)
by the Chinese remainder theorem satisfying this additional
requirement and all the requirements on \(m\).
At the two places over \(v_i\) the new pair of square
classes has valuation vectors \((1,0),(0,1)\) in some
order. This proves the induction.
Finally \(p_i^*\Vert D(m)\) forces ramification.
Locally \(f_m(Z+\zeta_3)\) is Eisenstein when
\(m\equiv3\zeta_3\), since \(f_m(\zeta_3)=m-3\zeta_3\)
and \(f_{3\zeta_3}(Z)=(Z-\zeta_3)^3\).
Use the conjugates in the other case. Unit discriminant
elsewhere at the prescribed primes gives unramifiedness.
This proves both assertions.

Thus \(M_i\equiv1\bmod3,\ 3\mid H_i\).
All the auxiliary primes used in the construction of the
families are greater than three. To begin, use
\(M_0=3001,H_0=147,\ p_0^*=7\). Indeed
\[
              D(3001)=7\cdot37\cdot34807.
\]
The valuations of the two initial square classes at the
places over seven are \((-1,-2)\) and \((-2,-1)\), up to
ordering. This gives the required independence directly.

Suppose the selected label is \(m\) and we want to exclude
another label \(l\) belonging to entry \(i\). For each
such \(l\) we can effectively find arbitrarily large primes
\(q\) with
\begin{equation}\label{eq:prime120}
\begin{gathered}
 q\equiv-1\bmod12,\qquad B(m)\text{ a nonzero square modulo }q,\\
 f_m\text{ split with distinct roots},\qquad
 f_l\text{ irreducible modulo }q,\\
 \operatorname{Frob}_q|_{N_i^*}\text{ conjugate to complex conjugation}.
\end{gathered}
\end{equation}
Here and below avoid the finite set of ramified primes in
the indicated fields and the primes of the two discriminants.
In fact \(K_l\not\subset N_i^*K_m\). In different families
this follows from ramification at \(p_i^*\). In one family
the intersection \(N_i^*\cap K_lK_m\) is trivial. Otherwise
it contains a cyclic cubic which would both split and be
inert at its designated prime, since the two distinct
cyclic cubics generate an elementary abelian extension.
Adjoining \(\zeta_{12},\sqrt{B(m)}\) to \(N_i^* K_m\)
does not change the noncontainment by the power of two
degree. Choose an automorphism trivial on this enlarged
field but nontrivial on \(K_l\). Multiply it by complex
conjugation, which acts trivially on both cubic fields
and on the real square root. Chebotarev~\cite{Cheb51}
gives \eqref{eq:prime120}. In particular, over \(q\)
the residue degrees in the compositum of \(E_i\) with
any unramified multiquadratic field divide two.
For an extra prime with no label to exclude one can use
complex conjugation alone.

\begin{lemma}\label{lem:sieve120}
Fix \(m\) and a finite nonempty set of distinct primes
\(q>39\) as just chosen. Put \(Q=\prod q\).
There are arbitrarily large positive integers \(t\)
for which
\begin{equation}\label{eq:almost120}
 f_m(B(m)t^{12})=Q d,\quad
 d>0,\quad (d,Q)=1,\quad \Omega(d)\le37 ,
\end{equation}
where \(\Omega\) counts prime factors with multiplicity.
Such \(t\) can be found by search.
\end{lemma}
\begin{proof}
Write \(g(t)=f_m(B(m)t^{12})\). Its degree is 36 and it
is irreducible. Indeed for a root \(\rho\) of \(f_m\),
\(K_m=\Q(\rho)\) is unramified at three by the unit
discriminant there, and \(\rho\) is a unit. At every
place above three the polynomial
\(X^{12}-B(m)/\rho\) is Eisenstein since \(3\Vert B(m)\).
A root of \(g\) thus has degree \(12\) over the cubic
field which it already generates over \(\Q\) through
its twelfth power. This gives degree 36 over \(\Q\).

At a chosen \(q\) the three roots of \(f_m\) have product
one, so at least one is a square. Division by \(B(m)\)
preserves this property. Since
\(\gcd(12,q-1)=2\), this quotient is a twelfth power.
We obtain a simple root of \(g\), and can lift it modulo
\(q^2\) to make its value divisible exactly once by \(q\).
Combine the lifts into \(t_0\bmod Q^2\). Then
\[
                     G(v)=g(t_0+Q^2v)/Q
\]
has integer coefficients, is irreducible over \(\Q\) and
has no fixed prime divisor. At a divisor of \(Q\) it is
a nonzero constant modulo that prime. At any other prime
take the argument of \(g\) congruent to zero to obtain
\(-1\) before division. Richert's weighted sieve
\cite[(12.41)--(12.46)]{Richert120} gives infinitely
many positive integers \(v\) with at most \(36+1\)
prime factors in the value. Eventual positivity follows
from the leading coefficient. This argument needs no
uniform bound for the first successful \(v\).
\end{proof}

\section{Adjoining a single square root}
\begin{theorem}\label{th:tag120}
There is a computable totally real Galois extension
\(L/\Q\) with group \(\prod_{\mathbb N} C_2\).
Every \(EL\), with \(E\) a number field, has effective
Northcott and decidable membership, also for
\(\mathcal O_{EL,S}\). With \eqref{eq:first120}, each
row below gives a partition by the outputs of \(W_j(e)\).
Here \(k\ge1\) is arbitrary and \(Q_k=\sum_{a=1}^k x_a^2\).
\[
\begin{array}{c|c|c}
  \text{equation}&\text{domain in coordinate order}&\text{degree}\\ \hline
  z^2=H_m(U)&\Z\times\mathcal O_L&3\\
  z^2=H_m(Q_k)&\Z^k\times\mathcal O_L&6\\
  z^2=H_m(T^3)&\mathcal O_L^2&9\\
  z^2=H_m(Q_k^3)&\mathcal O_L^{k+1}&18
\end{array}
\]
Every last coordinate in the first two rows has absolute
degree exactly two. Both signs occur. In each of the last
two rows every output supplies a point whose preceding
coordinates are ordinary integers and whose last coordinate
has degree two. The partitions in the first two rows also
hold on restricting the last coordinate to positive square
roots in \(L\) of positive nonsquare integers.

For each \(E,S\) and \(k\ge1\) one can compute another
input polynomial \(m=m(j,e)\) giving the same partitions
for the first two rows with the last coordinate in any ring
\[
              \mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}.
\]
The first row even allows \(U\in\mathcal O_{E,S}\), with
\([E(z):E]=2\) at every point. The third row works over
\(R^2\). The fourth works over \(R^{k+1}\) for totally
real \(E\) and empty \(S\). For arbitrary \(E,S\) we
can replace \(Q_k\) there by the polynomial \(V_k\)
defined below. Each output still supplies a point with
ordinary first coordinates and \(z\in\mathcal O_L\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:tag120}]
Start with \(B=\Q\), using the letter without an argument
for the current multiquadratic layer. Enumerate the entries,
adding one per stage. For an entry with index \(i\) assign
\[
        m=M_i+H_i\big(h_i+(j+e)^2+j\big)^2 .
\]
The polynomial is injective on pairs in \(\mathbb N^2\).
After removing the outer square and \(h_i\), the integer
square root recovers \(j+e\), and then \(j\) is determined.
The inverse on its range and the range test are effective.
At assignment use Lemma~\ref{lem:list120} with the ramification
of \(E_i B\) and the rational support of \(S_i\) included in
\(\Sigma\). Take \(h_i\ge0\) so large that every assigned label
exceeds the entire list. Thus neither curve has a point at
any assigned label over the current upper ring. At the first
entry we take \(h_0=0\) by the obstruction at three.
From assignment on, \(E_iB\) never contains \(K_l\) for
any of its labels \(l\). Indeed \(K_l\) ramifies at \(p_i^*\)
and is not contained in \(E_i\), and the further extension
has degree a power of two. In particular \(H_l\) has no
zero in any of the layers under consideration.

Dovetail all assigned computations and serve each new
distinct output for its entry and input once in a fair
queue. Serve at most one request per stage. Let \(m\) be
the label of the request and \(s\) the number of the
extension step. We seek
\begin{equation}\label{eq:step120}
       a=H_m(t^{12})>0,\qquad B'=B(\sqrt a).
\end{equation}
Before choosing \(t\) include in \(\Sigma\) the primes of
\(B(m)\), all rational denominator primes and all ramified
primes of the active \(E_i B\), as well as the fixed primes
required in Lemma~\ref{lem:list120}. Compute that lemma's
finite list and keep the labels of active entries, adding
\(m\) if necessary. For every other retained label \(l\)
choose a distinct \(q\) as in \eqref{eq:prime120}. Choose
one extra prime \(p_s\) with the same conditions for \(m\)
but no excluded label. All these primes are outside
\(\Sigma\). Take \(p_s>2^{100s}\), subject also to the
height condition below. By Lemma~\ref{lem:sieve120} choose
\(t\) with \eqref{eq:almost120} for these primes.

Each chosen prime divides \(a\) exactly once. Thus \(E_iB'\)
is quadratic over \(E_iB\) for every active entry and is
totally ramified at all places above the chosen primes.
Outside \(\Sigma\) the only other possible ramification
comes from at most 37 primes. The precomputed list therefore
covers every assigned label that could have a point on
either curve over any active upper ring after the step.

Reject the candidate in either of the following situations.
\begin{enumerate}
\item For any retained label of any active entry, including
the served one, the degree-nine curve gains an integral
point outside the allowed places with \(T\notin E_iB\).
\item Some previously retained nonzero quartic target for
an active entry acquires a new decomposition over its
enlarged upper ring.
\end{enumerate}
We retain the quartic targets as follows. For every new
degree-nine curve point of the entry compute all
decompositions \(T=V_k(\mathbf x)\) in its current upper
ring. Traverse the tree from the root, keeping each
nonzero target encountered, including those with no
decomposition. The lists are initially empty. Before any
step they are finite. No old decomposition problem can
acquire a new solution without a first change at a retained
target, since the zero target has only the zero decomposition.

For the totally real entries without denominators we need
to protect the sums of squares as well. For
\(\alpha\in E_iB'\setminus E_iB\) and the nontrivial
relative automorphism \(\sigma\) one has
\((\alpha-\sigma\alpha)^2=a w^2\) with
\(w\in(E_i B)^\times\). The valuation at every place
over \(p_s\) in \(E_i B\) is odd, possibly negative.
Writing \(h=\log H\), the product formula and the height
inequality for a sum give
\[
  \log p_s\le 2h((\alpha-\sigma\alpha)^2)
                       \le 8h(\alpha)+4\log 2 .
\]
Indeed the absolute local logarithms above \(p_s\)
alone contribute at least \(\log p_s\), since \(p_s\)
is unramified in the old field. Take \(p_s\) large
enough to exclude all new elements of height at most
\(\max(1,H(T)^{1/2})\) for the finitely many old points
of those entries. This protects all lengths of the
sum of squares at once.

All rejections are effective by the point lists above.
On rejection change the extra prime, making it larger and
unramified in every previously rejected candidate field
of this step, including the active composita. Repeat the
sieve with the same finite label list. Each entry thus
tries distinct quadratic extensions of its old ground
field. The finiteness for conjugate pairs excludes only
finitely many candidates for each of the finitely many
tests. Hence the search terminates.

We now prove that no label \(l\ne m\) gains any solution.
Only retained labels need to be considered. On the first
curve \(U\) is already in \(E_i\) by the domain restriction.
On the other curve \(T\) belongs to \(E_iB\) by acceptance.
Thus in either case a new point would require a new
\(z\) with square in \(E_iB\). It would generate the
quadratic extension, ramified at the prime \(q\) chosen
for \(l\). At any place over this odd prime the right
hand side is integral and must vanish in the residue
field, since adjoining a square root of a unit is
unramified. But \(q\nmid B(l)\) by \(q\equiv-1\bmod4\)
and \(q>39\), and \(f_l\) has no root in a residue field
of degree one or two. This is a contradiction.
The protection of old decompositions completes the
exclusion for all rows.

For the served label, \(U=t^{12}\), \(T=t^4\) and
\(z=\sqrt a\) give new points in both curves.
The first value is the square of \(t^6\) and the second
the square of \(t^2\). Pad each with zero coordinates.
For \(V_k\) take \(x_1=t\) and all other coordinates
zero when \(k>1\), or \(x_1=t^4\) for \(k=1\).
This proves nonemptiness of each required group of
new points. The finite point lists give the whole group,
by subtracting the old lists from the new ones. For
the first curve use the fixed ground restriction on
\(U\), and for ordinary sums enumerate their integer
decompositions. For each output its step can be found
by simulation.

Replace \(B\) by \(B'\) and continue. There are infinitely
many requests, and the new square class at every step
is independent by the extra prime. The resulting union
\(L\) is totally real, Galois and has the asserted group.
Every solution over the upper ring occurs at a finite
stage. The preceding height inequality bounds the layer
needed to list all elements up to any fixed height after
assignment of the base field. In a finite layer an element
of degree \(d\) and height at most \(H_0\) has primitive
minimal polynomial with coefficients at most \(2^dH_0^d\)
in absolute value, by expansion into linear factors.
Thus a finite search suffices. Membership follows by
using a height bound for the element under test, and
integrality away from \(S\) by checking denominators
in a layer containing it.

For the ground restriction on \(U\), the square \(z^2\)
belongs to \(E_i\), but \(z\notin E_i\) since otherwise
the point would already exist at assignment. Indeed
integrality away from the given places descends to
the subfield. This proves the degree assertion, also
over \(\Q\) for ordinary first coordinates. Intersect
each upper-ring group with the indicated smaller domain.
The prescribed points survive in each case, including
the positive sign in the mixed case. Testing membership
gives the effective assertion wherever required.
Finally the degrees follow from the cubic in
\eqref{eq:tag120}, with a cube and a quadratic form
in the fourth row.
\end{proof}

\begin{example}\label{ex:tag120}
The labels in \eqref{eq:first120} for \((j,e)=(0,0)\)
and \((0,1)\) are \(m=3001\) and \(l=3148\).
We illustrate the exclusion of the second while
serving the first, without assuming anything about
the actual programs. The following computations use
\(g(t)=f_m(B(m)t^{12})\).
\[
\begin{array}{c|r|c|r|r|r}
 q&B(m)\bmod q&\text{roots of } f_m\bmod q&t&
 B(m)t^{12}\bmod q&g(t)\bmod q^2\\ \hline
 47&14&10,13,17&5&17&1645\\
 1223&118&216,401,1161&224&401&1411342
\end{array}
\]
At both primes \(f_l\) has no root. For instance
\(14\cdot5^{12}\equiv17\bmod47\), and the last
column is \(35\cdot47\) and \(1154\cdot1223\),
respectively. The two choices combine to
\(t=656625255\bmod (47\cdot1223)^2\).
They test two simultaneous divisibility conditions.
Neither the almost-prime assertion nor acceptance
of a field layer follows from this finite example.
\end{example}

\begin{corollary}\label{cor:tag120}
For three or four unknowns, solubility is computably
enumerable complete both for the mixed domain in the
second row and for the common ring in the fourth row.
Every computably enumerable subset of \(\mathbb N\)
has a finite-fold representation in each row, with the
indicated degree bound. With a single unknown over
\(\mathcal O_L\), solubility is decidable.
\end{corollary}
\begin{proof}
Use a fixed program recognising a complete computably
enumerable set, or one printing just one value if it
accepts. Enumeration gives the upper bound. With a single
unknown, list the roots in the algebraic closure and test
membership, treating the zero polynomial separately.
\end{proof}

None of the four equations has a point with all
coordinates in \(\Z\). Indeed \(m\equiv1\bmod3\) throughout
the construction. Thus \(3\Vert B(m)\) and
\(f_m(B(m)u)\equiv-1\bmod3\) for \(u\in\Z_3\).
This also gives a local obstruction over \(\Z_3\).

\subsection{An integer predicate and the role of the field}

\begin{corollary}\label{cor:predicate120}
There is a decidable set \(\mathcal A\) of positive
integers, closed under multiplication and containing all
positive squares, for which
\[
        \exists\, u\in\Z\quad H_m(u)\in\mathcal A
\]
is computably enumerable complete as a problem in
\(m\ge3000\). The same holds with \(u\) replaced by
a sum of any fixed positive number of ordinary integer
squares. For each computably enumerable set the input
map can be taken to be the polynomial \eqref{eq:first120}
with a fixed program index, with finitely many witnesses
at each input.
\end{corollary}
\begin{proof}
Take \(\mathcal A=\{a\in\Z_{>0}:\sqrt a\in L\}\).
It is decidable by membership in \(L\), and its image
in the rational square-class group is a subgroup.
An integral rational radicand has an integral square
root in \(L\) whenever it has a square root there.
At the prescribed labels zero is impossible and negative
radicands have no square root in the totally real field.
Thus the first two rows of Theorem~\ref{th:tag120}
give the reductions and the finiteness of each fibre. Enumeration gives completeness.
\end{proof}

The predicate carries substantial information even though
each individual membership test terminates. For instance
one cannot replace \(\mathcal A\) by a fixed finite union of
rational square classes. For each positive squarefree
representative \(d\) the equation \(H_m(u)=d v^2\)
has an effective finite integral point list by
\cite[Theorem 2.2]{BEG}, and decomposing a fixed ordinary
integer into a prescribed number of squares is effective.
In particular, restricting the first two rows to any
fixed number field in the last coordinate makes these
families decidable. Only its finitely many quadratic
subfields can contribute nontrivial classes. In a field
with no real embedding one includes the negative
squarefree representatives as well, using the same
bound with a signed coefficient.
The last coordinate in the mixed construction therefore
ranges over a fixed infinite field, even though each
individual witness has degree two. No reduction here
removes the predicate over ordinary integers.
\section[Degree seven over a common ring]{Degree seven over a common ring}
\label{sec:seven120}

The cube in the third row of Theorem~\ref{th:tag120}
raises the genus of a double cover to four. Genus three
already suffices for the argument with conjugate pairs.
We reach it by multiplying the original cubic by a quartic.
The difficulty is to ensure that neither factor has a root
at the prime used to exclude an unwanted label. A cyclic
quartic has an element acting as a four-cycle. We arrange
this action at the same prime that makes the cubic inert.

Use the notation of Definition~\ref{def:tag120}. Set
\(n=42002\) and define
\begin{equation}\label{eq:seven120}
\begin{aligned}
 A_m&=3\prod_{i=1}^{n}(m^2+i^2),& a_m&=25m+2,\\
 g_m(X)&=X^4-a_mX^3-6X^2+a_mX+1,\\
 P_m(U)&=A_m f_m(A_mU),&
 R_m(T)&=P_m(T)g_m(A_mT).
\end{aligned}
\end{equation}
The large value of \(n\) permits an elementary sieve
estimate for a product. It affects the input degree.

\begin{theorem}\label{th:seven120}
There exists a computable totally real Galois extension
\(L_7/\Q\) with group \(\prod_{\mathbb N}C_2\).
Every \(EL_7\) for a number field \(E\) has effective
Northcott and decidable membership, also for its ring
of integers outside any given finite set of places of \(E\).
For \(m\) given by \eqref{eq:first120} and any \(k\ge1\),
each of the following solution sets partitions into
nonempty finite sets indexed by the distinct outputs
of \(W_j(e)\).
\[
\begin{array}{c|c|c}
 \text{equation}&\text{domain}&\text{degree in the unknowns}\\ \hline
 z^2=P_m(U)&\Z\times\mathcal O_{L_7}&3\\
 z^2=P_m(Q_k)&\Z^k\times\mathcal O_{L_7}&6\\
 z^2=R_m(T)&\mathcal O_{L_7}^2&7\\
 z^2=R_m(Q_k)&\mathcal O_{L_7}^{k+1}&14
\end{array}
\]
Here \(Q_k=\sum_{i=1}^k x_i^2\). All further conclusions
of Theorem~\ref{th:tag120} hold with these equations and
\(L_7\) in place of \(L\), including those for general
\(E,S\) with a computable change of the input polynomial.
In particular the last row over an arbitrary intermediate
ring uses \(V_k\) in place of \(Q_k\) when required.
The first two rows have only quadratic last coordinates
over \(\Q\) for ordinary integer first coordinates.
\end{theorem}

\subsection{A sieve for products}

\begin{lemma}\label{lem:brun120}
If \(G\in\Z[v]\) has degree between one and 28,
positive leading coefficient and no fixed prime divisor,
then infinitely many positive integers \(v\) satisfy
\(G(v)>0\) and \(\Omega(G(v))\le42000\).
\end{lemma}
\begin{proof}
We include a coarse version of Brun's argument to avoid
an irreducibility assumption. Write \(r_p\) for the number
of zeros of \(G\) modulo \(p\), so \(r_p<p\) and \(r_p\le28\).
Choose \(w>56\) large enough that for \(y\ge w\)
\[
 \sum_{y<p\le y^2}r_p/p\le23.
\]
This follows from the prime reciprocal sum of Mertens,
since \(28\log 2<23\), see also \cite{GL118}.
By a linear substitution into one arithmetic progression
we can avoid the primes through \(w\), leaving \(r_p\)
unchanged for \(p>w\). Use \(G\) again for the result.

For \(X\) large put \(z=X^{1/1500}\) and partition
\(w<p\le z\) into nonempty blocks obtained by intersecting
this range with
\((z^{2^{-j-1}},z^{2^{-j}}]\), \(j\ge0\). The last shortened
interval also has reciprocal sum with weights \(r_p\) at
most 23, by comparison with \((w,w^2]\).
If \(h_j\) primes of block \(j\) divide \(G(v)\), write
\(I_j=\mathbf 1_{h_j=0}\) and, with \(K_j=256+2j\), put
\[
 U_j=\sum_{a=0}^{K_j}(-1)^a\binom{h_j}{a},
 \qquad D_j=\binom{h_j}{K_j}.
\]
The even and odd truncations of inclusion and exclusion
give \(0\le I_j\le U_j\) and \(U_j-I_j\le D_j\).
Telescoping yields
\[
 \prod I_j\ \ge\ \prod U_j-\sum_jD_j\prod_{i\ne j}U_i .
\]

First average the right hand side in the model where
divisibility by distinct primes is independent with
probabilities \(r_p/p\). Then
\[
 \mathbb E U_j\ge\prod_{p\text{ in block }j}(1-r_p/p)
       \ge e^{-46},\qquad
 \mathbb E D_j\le 23^{K_j}/K_j!\le4^{-K_j}.
\]
The last inequality uses \(23e/256<1/4\).
Since \(\sum_{j\ge0}e^{46}4^{-K_j}<1/2\), independence
between blocks gives a lower bound
\(\frac12\prod_{w<p\le z}(1-r_p/p)\gg(\log z)^{-56}\)
by Mertens' theorem and \(\log(1-u)\ge-2u\) for
\(0\le u\le1/2\).

Now sum over integers in \(X<v\le2X\).
In each product a squarefree divisor \(d\) occurs at most
once, with coefficient of modulus one and
\[
        d\le z^{\sum_{j\ge0} K_j2^{-j}}=z^{516}.
\]
By the Chinese remainder theorem its count differs
from \(X\prod_{p\mid d}(r_p/p)\) by at most
\(\prod_{p\mid d}r_p\le d\).
All products together therefore give error at most
\(O((1+\log\log X)z^{1032})=o(X/(\log X)^{56})\).
There are arbitrarily large arguments avoiding all primes
up to \(z\). Their positive values are \(O_G(X^{28})\),
so \(\Omega\le42000+o(1)\). Integrality gives the assertion.
The result only guarantees termination of search, so no
effective choice of \(w\) is needed by the construction.
\end{proof}

\subsection{Making both factors rootless at an excluded label}

Use the families \eqref{eq:family120q} with the following
extra requirement. For each entry \(i\) there is an odd
prime \(r_i\ne3\) unramified in \(N_i^*\) such that
\[
               r_i\Vert a_l^2+16
       \quad\text{for every label }l\text{ of the entry}.
\]
For the first entry \(r_0=5\) works since
\((25l+2)^2+16\equiv20\bmod25\). At subsequent entries
choose a fresh prime \(r_i>5\) congruent to one modulo four,
avoiding all previous moduli, all ramification of \(N_i^*\)
and all other primes being prescribed. The polynomial
\((25X+2)^2+16\) has two simple roots there. Use a lift of
one root modulo \(r_i^2\) of valuation exactly one for the
polynomial value, including \(r_i^2\) in \(H_i\) before
choosing \(v_i\). The independence argument at \(v_i\)
is unchanged.

The quartic in \eqref{eq:seven120} belongs to the classical
family of simplest quartic polynomials \cite{Lazarus120}.
For clarity we check the required facts without a
squarefreeness hypothesis on \(a_l^2+16\). Put \(y=X-1/X\).
Then \(g_l(X)/X^2=y^2-a_ly-4\), whose two real roots
are interchanged by \(y\mapsto-4/y\). Each has two real
preimages. The rational map \(X\mapsto(X-1)/(X+1)\)
induces that interchange, and its square is \(X\mapsto-1/X\).
It thus cycles the four roots. Galois commutes with this
cycle and so acts through its cyclic centraliser.
The valuation at \(r_i\) makes \(a_l^2+16\) a nonsquare,
so some element exchanges the two \(y\)-values. It is
an odd power of the cycle. The splitting field \(C_l\)
is cyclic of order four with unique quadratic subfield
\(\Q(\sqrt{a_l^2+16})\). In particular \(g_l\) is
irreducible, and \(f_l g_l\) is separable.

Fix the served label \(m\), and a different label \(l\)
of entry \(i\). Write \(\rho_1,\rho_2,\rho_3\) for the
roots of \(f_m\). Consider
\[
 M=N_i^* K_m K_l\big(\zeta_{12},\sqrt{\rho_1},
                              \sqrt{\rho_2},\sqrt{\rho_3}\big).
\]
The inertia at \(r_i\) in \(M\) has odd order. In fact
\(N_i^*(\zeta_{12})\) is unramified there, the two cubic
fields together have odd degree, and adjoining square
roots of units at an odd prime is unramified. The
\(\rho_j\) are units by monicity and constant term.
The quadratic subfield of \(C_l\) ramifies at \(r_i\),
so \(C_l\cap M=\Q\).

By the argument for \eqref{eq:prime120}, \(K_l\) is
not contained in \(N_i^*K_m\), and adjoining the displayed
roots of unity and square roots cannot change this.
Choose an automorphism of \(M\) fixing that enlarged
field without \(K_l\), nontrivial on \(K_l\), and
compose with complex conjugation. Extend it to \(MC_l\)
by a generator on \(C_l\). Chebotarev gives arbitrarily
large primes \(q\) in the resulting conjugacy class.
We may avoid any fixed finite set, including discriminants
and resultants of the two pairs of polynomials.
At these primes
\begin{enumerate}
\item \(q\equiv-1\bmod12\), and all residue degrees in
\(E_i\) composed with any multiquadratic field unramified
at \(q\) divide two,
\item \(f_l,g_l\) are irreducible of degrees three and
four modulo \(q\),
\item \(f_m\) has three distinct roots modulo \(q\),
one a square and two nonsquares.
\end{enumerate}
For the last assertion \(f_m\) has one positive and two
negative real roots by its signs at \(-1,0\) and the
two ends of the real line. Complex conjugation therefore
fixes one square root and negates the other two. Frobenius
has the same pattern up to permutation, giving the asserted
residue characters. This avoids imposing any condition
on the square class of \(A_m\). For the extra prime without
an excluded label use complex conjugation alone in the
field generated by \(K_m,\zeta_{12}\) and the three
square roots.

\subsection{Two steps for each output}

\begin{proof}[Proof of Theorem~\ref{th:seven120}]
Make the following changes to the construction in
Theorem~\ref{th:tag120}. Use the two curves
\(z^2=P_m(U)\) and \(z^2=R_m(T)\), with the same ground
restriction on \(U\). The second has genus three and
the same independent canonical evaluations at conjugate
points with distinct \(T\). Both effective point lists
are available by \cite[Theorem~2.2]{BEG}. The cubic
has no zero over \(E_i B\) at the corresponding labels,
as before. For the quartic we must also exclude a root
there. The quadratic subfield of \(C_l\) is ramified at
\(r_i\), so \(C_l\cap N_i^*=\Q\). Hence the cyclic quartic
extension \(E_i C_l/E_i\) cannot be contained in the
multiquadratic extension \(E_i B/E_i\).

In Lemma~\ref{lem:list120} replace 39 by \(n\), and
37 by \(n-2\), enlarging the required prime set
accordingly. At a prime of a factor of \(A_l\) outside
that set we have \(g_l(A_lT)\equiv1\) for an integral
\(T\). Thus the two unaffected indices still give the
same effective quartic bound for both curves. At the
first entry \(3\Vert A_m\) and both right hand sides
have valuation one over \(\Z_3\). This permits exactly
the initial polynomial \eqref{eq:first120}.

For each request serve the label twice consecutively,
first on the cubic and then on the degree-seven curve.
Recompute the finite list before each step. With
\(W=A_m t^4\) put
\[
   h(t)=f_m(W)\quad\text{or}\quad h(t)=f_m(W)g_m(W),
\]
respectively. At each prescribed prime \(q>n\), \(A_m\)
is a unit. Choose a root of \(f_m\) with its square
class. Since \(\gcd(4,q-1)=2\), the quotient of this
root by \(A_m\) is a fourth power. The root of \(h\)
so obtained is simple, by the avoided resultants and
discriminants. As in Lemma~\ref{lem:sieve120}, take
\(Q\) the product of all prescribed primes and choose
\(t_0\bmod Q^2\) with valuation exactly one for \(h(t_0)\)
at each. The polynomial
\[
                    h(t_0+Q^2v)/Q
\]
has degree 12 or 28, positive leading coefficient and
no fixed prime divisor since \(h(0)=-1\) and the
values after division are units at primes of \(Q\).
Lemma~\ref{lem:brun120} supplies arbitrarily large \(t\)
such that, outside the prescribed primes, at most
\(42000=n-2\) further primes divide \(h(t)\).

Adjoin \(\sqrt{A_m h(t)}\) and test the candidate as
before. Reject every new point with new \(T\) on the
degree-seven curves of retained labels and every new
decomposition at a previously retained nonzero quartic
target. Use the same extra prime size for old sums of
squares. The genus-three finiteness argument and fresh
ramification prove termination for each of the two
steps separately. At a different label a new square
root would force a zero of \(f_l\) or \(g_l\) at the
assigned prime over a residue field of degree dividing
two, which is impossible. Old points cannot acquire
new decompositions by the same checks. Hence all
solutions appearing in the two steps belong to the
served label, even if the first step already produces
points on the second curve.

The argument \(t^4\) at each step is an ordinary square.
It also has the prescribed \(V_k\)-decomposition on the
second step. Thus the groups formed by taking differences
of lists over the two steps are finite and nonempty in
every stated domain. The height estimate and the proof
of the degrees of the mixed coordinates are unchanged.
This gives all assertions.
\end{proof}

\begin{example}
For \(m=3001,l=3148\), take \(q=84407\). The three roots
of \(f_m\) are \(42300,51168,78347\) modulo \(q\).
We have \(A_m\equiv15597\), and \(t=7828\) gives
\(W=A_m t^4\equiv78347\). Direct reduction yields
\[
  f_m(W)\equiv72642q,\qquad
  f_m(W)g_m(W)\equiv42443q\pmod{q^2}.
\]
The polynomial \(f_l\) has no root modulo \(q\), and
\(a_l^2+16\) is a nonsquare there. The four-cycle
argument gives irreducibility of \(g_l\) modulo \(q\).
This verifies one simultaneous choice at a single prime.
\end{example}

\begin{corollary}\label{cor:seven120}
Over the fixed ring \(\mathcal O_{L_7}\) the existence
of a point on the curves \(z^2=R_m(T)\) is computably
enumerable complete. The same holds in three and four
unknowns in degree fourteen. Each of these families
gives finite-fold representations of all computably
enumerable sets by fixing a program index. The curves
are smooth and geometrically integral, as are
\(z^2=R_m(Q_k)\) at the specified labels.
\end{corollary}
\begin{proof}
Use programs printing one value on acceptance as in
Corollary~\ref{cor:tag120}. For smoothness a singular
point would require \(z=0\), a root of \(R_m\) at the
argument, and vanishing of all derivatives of the
argument since \(R_m\) is separable. For \(Q_k\) this
forces all coordinates to vanish, whereas \(R_m(0)=-A_m\).
Geometric integrality follows since \(R_m(X^2)\) has
simple roots, so specialising all but one of the
coordinates to zero rules out a polynomial square even
over the algebraic closure. For the curve itself use
separability directly.
\end{proof}

\subsection{Keeping an ordinary coordinate}

An attempt to return to ordinary integers would retain
\(x_1,\ldots,x_k\) and ask one additional integer to
certify that \(P_m(Q_k)\) has its square root in \(L_7\).
We show that the construction can preclude this even for
a single fixed input. It matters here that the entire
set of successful first coordinates should be preserved.

\begin{lemma}\label{lem:gap120}
Let \(C\) be an affine algebraic set over \(\Q\) of
dimension at most one, and let \(x\) be one of its
coordinates. If \(x(C(\Z))\) is infinite, its absolute
values contain an eventually strictly increasing unbounded
sequence with bounded consecutive ratios.
\end{lemma}
\begin{proof}
One geometric curve component carries infinitely many
distinct values at integer points. It is defined over
\(\Q\), since otherwise these points belong also to a
distinct conjugate component. Choose a nonsingular
integral point \(P\) on it. By the integral point
criterion of Alvanos, Bilu and Poulakis
\cite[Theorem~1.2]{ABP}, the smooth completion has
genus zero, with one place at infinity or two places
conjugate over a real quadratic field. The point \(P\)
identifies the completion with a projective line over
\(\Q\).

In the first case take the parameter \(t\) to vanish
at \(P\) and have its pole at the missing place.
Every affine coordinate is a polynomial in \(t\) with
rational coefficients and integral constant term.
Multiples of a common denominator give the sequence,
since \(x\) is nonconstant.

In the second case let \(K\) be the real quadratic
field and take \(t\) to have its simple zero and pole
at the two missing places and value one at \(P\).
Then \(\bar t=1/t\) and every affine coordinate is
a Laurent polynomial in \(t\) over \(K\). Let \(M\)
clear their coefficients. Take a norm-one unit
\(\epsilon>1\) congruent to one modulo \(M\mathcal O_K\)
by powering a fundamental unit. Evaluation at
\(t=\epsilon^j\) gives rational coordinates by
conjugation, and each differs from its value at \(P\)
by an algebraic integer. Thus all are integers.
Choose \(j\to+\infty\) or \(j\to-\infty\) so that the
leading Laurent term of \(x\) grows in modulus. The
ratios tend to a positive power of \(\epsilon\).
\end{proof}

\begin{theorem}\label{th:gap120}
The field \(L_7\) in Theorem~\ref{th:seven120} can be
chosen with the following additional property.
For every \(m\) in \eqref{eq:first120} with \(W_j(e)\)
infinite, neither of the sets
\[
 \{u\in\Z:\sqrt{P_m(u)}\in L_7\},\qquad
 \{x\in\Z:\sqrt{P_m(x^2)}\in L_7\}
\]
is the projection of the ordinary integer points of
an affine algebraic set of dimension at most one.
In particular for any \(k\ge1\) there is no polynomial
\(F\in\Z[x_1,\ldots,x_k,y]\) such that for every
\(\mathbf x\in\Z^k\)
\begin{equation}\label{eq:pointwise120}
 \sqrt{P_m(Q_k(\mathbf x))}\in L_7
 \quad\Longleftrightarrow\quad
 \exists y\in\Z\quad F(\mathbf x,y)=0 .
\end{equation}
The polynomial may be chosen separately for each input
in this assertion of impossibility.
\end{theorem}
\begin{proof}
At each extension step \(s\ge1\) serving a first-entry
label \(m\), compute all old ordinary arguments \(u\)
with \(\sqrt{P_m(u)}\) in the old field \(B\). This is
the first curve list restricted to \(\Z\). Put
\(M=\max(\{2\}\cup\{|u|:u\text{ on this list}\})\).
Require the extra prime to satisfy
\[
       p_s>\max_{|u|\le M^{s+1},\ u\in\Z}|P_m(u)|.
\]
This is an effective finite condition, also obtainable
by a coefficient bound. The proof of termination of
both steps is unchanged. At a newly successful ordinary
argument the square root generates \(B'/B\), ramified
above \(p_s\), and \(P_m(u)\ne0\). Thus \(p_s\mid P_m(u)\)
and \(|u|>M^{s+1}\). Steps for other labels supply no
new arguments.

Each printed output supplies a new positive square argument
on the cubic step. Both displayed sets are therefore
infinite. At each cut just before such a step all old
absolute arguments are at most \(M\), and all later
ones exceed \(M^{s+1}\). For the second set the analogous
thresholds are \(M^{1/2}\) and \(M^{(s+1)/2}\).
These cuts have arbitrarily large ratios and their
left endpoints tend to infinity. No unbounded sequence
as in Lemma~\ref{lem:gap120} is possible.

Finally put \(x_2=\cdots=x_k=0\) in
\eqref{eq:pointwise120}. A nonzero polynomial gives
a set of dimension at most one in \(x_1,y\), and the
zero polynomial would give every integer. Both cases
contradict the gaps for the second set.
\end{proof}

For instance a program printing \(0,1,2,\ldots\) on
every input gives this obstruction for every one of
its labels. The cases \(k=2,3\) preclude the indicated
replacement in three and four ordinary unknowns.
The theorem concerns equality at every tuple. It does
not preclude a reduction preserving only nonemptiness,
or one using a program printing at most one output.
\section{Square classes and one auxiliary integer}
\label{sec:class120a}

Theorem~\ref{th:gap120} concerns the arguments at a
single label. We now consider the square-root test itself.
For a nonzero \(F\in\Z[U,Y]\) put
\[
       D_F=\{u\in\Z:\exists y\in\Z,\ F(u,y)=0\}.
\]
Ganz~\cite[Theorem~11.6]{Ganz103} proves that a set of
this form contained in \(\Z_{\ge0}\) has \(O(\sqrt X)\)
elements up to \(X\). This estimate allows an infinite
union of sufficiently sparse square classes. We count the
classes on which a single equation can have many witnesses.

\begin{theorem}\label{th:classes120a}
Suppose \(D_F\subseteq\Z_{\ge0}\) and \(r=\deg_Y F\).
There are at most \(\lfloor r/2\rfloor\) positive squarefree
integers \(d\) for which the estimate
\[
    \#\{1\le t\le T:d t^2\in D_F\}=O_{F,d}(\sqrt T)
\]
fails. In particular an equation with one auxiliary integer
representing precisely a union of \(s\ge1\) distinct positive
square classes together with zero has least possible
auxiliary degree \(2s\). An infinite union of such classes
has no representation with one auxiliary integer, whether
or not zero is included.
\end{theorem}

\begin{proof}
First consider irreducible factors over \(\Q(U)\).
If \(Y=b(U)\) is a rational function root, divide it
into a polynomial part and a proper fraction.
The polynomial part has bounded denominators on integer
arguments. A nonzero proper fraction tends to zero and
never vanishes outside a finite set. Thus in that case
there are only finitely many integral values. For a
polynomial \(b\), one integral value on an integer
argument gives an entire residue class, including negative
arguments, by clearing a common denominator. This would
contradict \(D_F\subseteq\Z_{\ge0}\). Hence rational
function roots account for only finitely many inputs.

Under \(U=dt^2\) the extension of rational function
fields is \(\Q(U)(\sqrt{dU})\). Any irreducible factor
of degree greater than one acquiring a root in this
extension has degree two and generates that very field.
Two different positive squarefree \(d\)'s give different
extensions, since their quotient is not a square in
\(\Q(U)\). This accounts for at most \(\lfloor r/2\rfloor\)
exceptional values.

For every other \(d\), remove those rational function
roots and factor \(F(dt^2,Y)\) over \(\Q\). Factors
depending only on \(t\) give finitely many inputs.
Every remaining factor has \(Y\)-degree at least two.
We recall the relevant counting argument from
\cite[proof of Theorem~11.6]{Ganz103} to make clear
why no progression remains. A component with infinitely
many integer points is geometrically integral, by
intersection with conjugates. Its normalisation has the
two possibilities in Lemma~\ref{lem:gap120}. Discard
the finitely many singular points.

With one place at infinity write \(t,Y\) as rational
polynomials in a parameter \(w\). The degree of the
polynomial giving \(t\) is the degree of the map to
the \(t\)-line, hence the \(Y\)-degree of the factor.
A rational \(w\) with \(t\) integral has bounded denominator
by the rational root test after clearing coefficients.
Consequently there are \(O(\sqrt T)\) possible \(w\)
when \(1\le t\le T\).

With two places conjugate over a real quadratic field,
use the parameter with one zero and one pole from
Lemma~\ref{lem:gap120}. It takes norm-one values.
Both \(w,w^{-1}\) are integral over the affine coordinate
ring after extending scalars to the quadratic field,
since both are regular on the affine normalisation.
Clearing finitely many denominators in monic relations
bounds the numerator and denominator ideals at integral
points. Hence \(w\) belongs to finitely many unit orbits.
In each orbit the nonconstant Laurent polynomial giving
\(t\) grows exponentially in modulus at both ends, since
its poles occur in a conjugate pair. This gives
\(O(\log(2T))\) values. Summing proves the estimate.

Every full class contributes all \(t\) along its own
sequence. For the matching upper bound take
\[
            F(U,Y)=\prod_{i=1}^{s}(U-d_iY^2).
\]
The squarefree representatives \(d_i>0\) give exactly
the specified classes and zero.
\end{proof}

\begin{example}
An equation representing zero and the three classes of
\(1,2,3\) must have degree at least six in \(Y\), even
if its \(U\)-degree is unrestricted. The polynomial
\((U-Y^2)(U-2Y^2)(U-3Y^2)\) attains it.
Thus the estimate controls the degree of the certificate
even when the combined set has order of growth \(\sqrt X\).
\end{example}

\begin{theorem}\label{th:full120a}
For an arbitrary nonzero \(F\in\Z[U,Y]\) one can compute
all nonzero signed squarefree integers \(d\) satisfying
\begin{equation}\label{eq:full120a}
       \forall t\in\Z\ \exists y\in\Z\quad F(dt^2,y)=0 .
\end{equation}
The output is a union of residue classes within the signed
squarefree integers, with at most \(\lfloor\deg_Y F/2\rfloor\)
additional singletons. Moreover one can either exhibit
\(M\ge1\) with \(M\Z\subseteq D_F\), or certify that no
such \(M\) exists and list at most
\(\lfloor\deg_Y F/2\rfloor\) values of \(d\) in total.
The answer to \eqref{eq:full120a} is unchanged if \(t\)
is restricted to positive integers.
\end{theorem}
\begin{proof}
Factor over \(\Q(U)\) and list the roots in \(\Q[U]\).
Choose a common positive denominator \(M\) for them,
using one for the empty list. For each residue of \(d\)
modulo \(M\), check whether for every \(t\bmod M\)
some listed polynomial takes an integral value at
\(dt^2\). A successful check covers the entire class of
\(d\), because each substitution gives a polynomial
identity in the original equation, also where leading
coefficients vanish.

For a quadratic factor with discriminant \(\Delta\)
in \(\Q(U)^\times\), test whether \(\Delta/U\) is a
rational constant times a square in \(\Q(U)\) by factoring
the numerator and denominator. If so, retain the signed
squarefree representative of that constant. These are
exactly the possible extra classes, by the extension
argument of Theorem~\ref{th:classes120a}. For each of
these finitely many \(d\) factor \(F(dt^2,Y)\) again,
now over \(\Q(t)\). List every polynomial root in
\(\Q[t]\) and test whether their integral residue
classes cover all integers, using a common denominator
for this new list.

To verify necessity, a nonpolynomial rational function
of \(U\) remains nonpolynomial under \(U=dt^2\), by
coprimality and the nonconstant denominator. Every
nonpolynomial rational root in \(t\) gives only finitely
many integral values. The higher-degree components in
\(Y\) account for \(O_{F,d}(\sqrt T)\) positive integers
\(t\le T\) by the preceding counting proof. A missed
residue class supplies a positive proportion, which
these other sources cannot cover. Thus passing the
finite test is necessary even to cover all positive
\(t\). It is sufficient for every integer \(t\).

Finally, if one of the original polynomial roots has
integral constant term, every multiple of \(M\) lies
in \(D_F\). Otherwise the first residue test always
fails at \(t\equiv0\bmod M\). Only the additional
singletons are possible. Containment of \(M'\Z\) for
some \(M'\) would force the polynomial roots to cover
all \(t\) divisible by \(M'\) for a nonexceptional \(d\),
up to \(O_{F,d}(\sqrt T)\) exceptions. Those divisible
by \(MM'\) alone contradict that estimate.
\end{proof}

\begin{example}
Take \(F(U,Y)=(2Y-U+1)(U-3Y^2)\). The polynomial
root \((U-1)/2\) fails at all even arguments. The
other factor has discriminant \(12U\), giving the
single candidate \(d=3\). Substitution gives \(Y=t\)
for every \(t\), so the only full class is \(3\).
In particular the presence of all odd integers in the
projection does not force even one other full class.
\end{example}

\begin{corollary}\label{cor:countclasses120a}
Let \(\mathcal A_7=\{u\in\Z_{>0}:\sqrt{u}\in L_7\}\).
It is decidable, multiplicatively closed, and for a
computable real \(c\) satisfies
\[
  \#(\mathcal A_7\cap[1,X])=c\sqrt X+O(X^{1/100}),
           \qquad 1<c<1+2^{-49}.
\]
It is not \(D_F\) for any integer polynomial in two
variables, even after adjoining zero to \(\mathcal A_7\).
\end{corollary}
\begin{proof}
Let \(\mathcal D\) be the positive squarefree
representatives of the radical classes. Each finite
subset of the independent generators gives one product
class, and these are all the classes, by the quadratic
subfields of finite multiquadratic extensions. Number
the successful steps starting at one. For a product
with largest index \(s\), the prime \(p_s\) occurs
to odd order because all earlier generators have even
valuation there. Hence its representative exceeds
\(2^{100s}\). There are \(2^{s-1}\) such products.
It follows that \(N(X)=\#(\mathcal D\cap[1,X])\ll X^{1/100}\)
and that
\[
     c=\sum_{d\in\mathcal D}d^{-1/2},\qquad
     0<c-1\le\tfrac12\sum_{s\ge1}2^{-49s}<2^{-49}.
\]
The geometric tail gives an effective error estimate
for computing \(c\). Partial summation gives
\(\sum_{d>X}d^{-1/2}\ll X^{1/100-1/2}\) over \(\mathcal D\).
Summing \(\lfloor\sqrt{X/d}\rfloor\) for \(d\le X\)
gives the claimed asymptotic. Apply
Theorem~\ref{th:classes120a} to the infinitely many
classes. Decidability and closure follow as in
Corollary~\ref{cor:predicate120}.
\end{proof}

\subsection{Finiteness and infinitude on a fixed family}

We record a consequence of the output partition.
The comparison with \cite[Theorem~11.5 and \S11.3]{Ganz103}
concerns the number of variables and the prescribed
family of curves. The coefficient inputs are integers.
The witnesses below lie in a fixed infinite extension.

\begin{corollary}\label{cor:hierarchy120a}
Let \(S_{j,e}\) be the solution set in any fixed row
of Theorem~\ref{th:seven120} with the displayed domains
and \(k\) fixed when present. Under computable many-one
reductions the following index sets have the indicated
completeness levels.
\[
\begin{array}{c|c}
  \text{condition}&\text{level}\\ \hline
 S_{j,e}\ne\varnothing&\Sigma^0_1\\
 S_{j,e}\text{ infinite}&\Pi^0_2\\
 S_{j,e}\text{ finite}&\Sigma^0_2\\
 \forall e\ S_{j,e}\text{ finite}\quad(\text{input }j)&\Pi^0_3
\end{array}
\]
In particular the last three conclusions hold for
the smooth affine curves of degree seven and genus
three in the third row. They also hold for the
three- and four-variable common-ring equations.
\end{corollary}
\begin{proof}
Equality and ring membership are decidable, so the
points can be enumerated without repetition. Nonemptiness
is existential, and infinitude says that for every
\(b\) some finite stage has at least \(b\) points.
Complementation and universal quantification give the
other upper bounds.

By the partition, finiteness of \(S_{j,e}\) is equivalent
to finiteness of \(W_j(e)\). To reduce any predicate
\(\forall b\,\exists t\,R(e,b,t)\) with computable \(R\),
print \(h\) when witnesses have been found for all
\(b\le h\). This yields infinitely many outputs exactly
for true inputs. Take complements for finiteness.
For a predicate \(\forall e\,\exists b\,\forall t\,R(n,e,b,t)\)
compute from \(n\) a program which on input \(e\) prints
at stage \(s\) the least \(b\le s\) passing all tests
\(t\le s\), or \(s+1\) if none passes.
The printed values eventually stabilise if a permanent
witness exists, and tend to infinity otherwise. This
proves the last lower bound. The first was proved in
Corollary~\ref{cor:seven120}.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{ABP} P. Alvanos, Yu. Bilu and D. Poulakis.
\href{https://arxiv.org/abs/0907.2097}{Characterizing algebraic curves with infinitely many integral points}.
arXiv:0907.2097, 2009. See \S1 for Siegel's theorem.
\bibitem{Faltings101} G. Faltings.
\href{https://doi.org/10.1016/B978-0-12-197270-7.50012-7}{The general case of S. Lang's conjecture}.
In \emph{Barsotti Symposium in Algebraic Geometry},
Perspect. Math. \textbf{15}, Academic Press, 1994, 175--182.
\bibitem{Shanks118} D. Shanks.
The simplest cubic fields.
\emph{Math. Comp.} \textbf{28} (1974), 1137--1152.
\href{https://doi.org/10.1090/S0025-5718-1974-0352049-8}{doi:10.1090/S0025-5718-1974-0352049-8}.
\bibitem{Hoshi118} A. Hoshi.
On correspondence between solutions of a family of cubic Thue
equations and isomorphism classes of the simplest cubic fields.
\emph{J. Number Theory} \textbf{131} (2011), 2135--2150.
\href{https://doi.org/10.1016/j.jnt.2011.05.001}{doi:10.1016/j.jnt.2011.05.001}.
\bibitem{Sh103} A. Shlapentokh.
\href{https://doi.org/10.1016/j.jalgebra.2006.11.007}{Diophantine definability and decidability in extensions of degree 2 of totally real fields}.
\emph{J. Algebra} \textbf{313} (2007), 846--896.
\bibitem{Ganz103} D. Ganz.
\href{https://hexagonmath.org/pdf/2612.00860v1}{The decidability frontier of Diophantine problems}.
Preprint, Hexagon 2612.00860v1 (2026), Theorems~5.2(3), 11.5 and 11.6.
\bibitem{BEG} A. B\'erczes, J.-H. Evertse and K. Gy\H{o}ry.
\href{https://doi.org/10.5486/PMD.2013.5748}{Effective results for hyper- and superelliptic equations over number fields}.
\emph{Publ. Math. Debrecen} \textbf{82} (2013), 727--756, Theorems 2.1 and 2.2.
\bibitem{Cheb51} J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{Algebraic Number Theory}.
Chapters 7--8, inertia groups and the Chebotarev density theorem.
\bibitem{Richert120} H. E. Richert.
\href{https://www.math.utoledo.edu/~codenth/Spring_13/3200/NT-books/Lectures_on_Sieve_Methods-Richert.pdf\#page=177}{Lectures on Sieve Methods}.
Notes by S. Srinivasan, Tata Institute of Fundamental Research,
Bombay, 1976, Chapter 12, equations (12.41)--(12.46).
\bibitem{GL118} S. R. Garcia and E. S. Lee.
\href{https://arxiv.org/abs/2007.10313v4}{Unconditional explicit
Mertens' theorems for number fields and Dedekind zeta residue bounds}.
arXiv:2007.10313v4, 2021.
\bibitem{Lazarus120} A. J. Lazarus.
\href{https://doi.org/10.1017/S0027763000003378}{On the class number and unit index of simplest quartic fields}.
\emph{Nagoya Math. J.} \textbf{121} (1991), 1--13, \S1.
\end{thebibliography}
\endgroup
\end{document}